%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Exact loss rate for exercise dates chosen one at a time},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 60G40, 91G20, 60J65},
  pdfkeywords={American put, optimal stopping, adaptive sampling, exercise boundary}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathcal F}
\newcommand{\ind}{\mathbf 1}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Exact loss rate for exercise dates chosen one...]{Exact loss rate for exercise dates chosen one at a time}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 25, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/exact-loss-rate-exercise-dates-chosen-one-time}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Consider a Black--Scholes put with no dividends, positive strike $K$, volatility, maturity and starting price, and constant real interest rate. The holder has $k$ exercise dates including expiry. The first is deterministic and each next date is fixed at the current one from the observed past. For $k\ge2$ the least loss $D_k$ relative to American exercise vanishes exactly at nonpositive rates or when immediate exercise is optimal. Otherwise $\log(K/D_k)/\sqrt{k}$ tends to $1/\sqrt{8}$ uniformly on compact sets of such starting prices. With all dates fixed in advance the least loss is of order $1/k$ for each such start. Lean 4 proves 9 of 9 stated results. Companion result page: \url{https://mathdiscoveries.org/results/exact-loss-rate-exercise-dates-chosen-one-time}.
\end{abstract}

\maketitle

\section{The price of committing to the next date}
At positive rates one attains the American value by exercising as soon as the price is at or below a boundary, and otherwise at expiry. Allowing the holder to name that random time as the next date would erase the scheduling problem. We require advance commitment even with continuous observation.

Let $B$ be Brownian motion with its usual augmented natural filtration. Take constant $r\in\mathbb R$, volatility $\sigma>0$, strike $K>0$, maturity $T>0$, deterministic start $s>0$ and no dividends. Write
\[
 S_t=s\exp((r-\sigma^2/2)t+\sigma B_t),\qquad
 g(x)=(K-x)^+.
\]
Let $V(t,x)$ be the supremum of expected discounted payoff from $(t,x)$ over stopping times through $T$, with discount from $t$. Put $A=V(0,s)$ and $G=V-g$.
An adaptive calendar consists of stopping times $0\le\tau_1\le\cdots\le\tau_k=T$, $k\ge1$. The first is deterministic and $\tau_{i+1}$ is $\FF_{\tau_i}$-measurable. Repetitions are allowed. Both zero, if used, and expiry cost a slot. Exercise $\theta$ is a stopping time equal almost surely to a listed date. Let $D_k(s)$ be $A$ minus the supremum of $\EE[e^{-r\theta}g(S_\theta)]$ over such pairs. Restricting every date to be deterministic defines the preset loss $P_k(s)$. Put $J_+=\{s>0:A>g(s)\}$.

\begin{theorem}[Calendar loss]\label{thm:main}
For $k\ge2$, $D_k(s)=0$ exactly when $r\le0$ or $A=g(s)$. For $r>0$,
\[
 \frac{\log(K/D_k(s))}{\sqrt{k}}\longrightarrow
 \frac1{\sqrt8}
\]
uniformly on each compact $J\subset J_+$. For each $s\in J_+$ at positive rate, $P_k(s)$ lies between positive multiples of $1/k$ for all $k\ge1$.
\end{theorem}
The proof uses twice the clock $u$ with $du=dt/Y_t^2$, where $Y_t=\sigma^{-1}\log(S_t/b(t))$ is the scaled distance to the boundary $b$ of Theorem~\ref{thm:boundary}. First, if $Y$ had no drift, the mean of $\sqrt Y$ before contact would decrease at rate $1/8$ in this clock, which suggests how long to wait before choosing again. A drift $\mu(t)$ of $Y$ adds $\mu(t)Y/2$ to the coefficient $-1/8$. At times bounded away from expiry this tends to zero with $Y$, but far from the boundary it can outweigh $1/8$. Section~\ref{sec:rule} controls it by a time weight and a small loss in the constant. Second, once the drift is removed, the survival exponent of $\log Y$ in a widening strip tends to the same value, which limits what any calendar can save. The logarithmic estimate does not establish an asymptotic prefactor for the loss.

\paragraph{Earlier results.}
Healy's Proposition 2~\cite{healy} applies for $r\le0$ and $r\le q$ with dividend yield $q=0$. The expiry-only comparison is also classical~\cite{albanese}. Howison~\cite{howison} studies equally spaced dates by matched asymptotics. Dupuis and Wang~\cite{dupuis} use a regular grid over an infinite horizon. Boundary corrections for random walks are studied in~\cite{lai}. Leduc~\cite{leduc}, Corollary 1, gives order $O(1/n)$ at grid times under his Section 2 assumptions, including a nonnegative asset in a right Markov state, nonnegative constant rate, martingale discounted price and bounded convex Lipschitz payoff with compact support on the nonnegative axis. His equation (9) allows immediate exercise. Optimal placement on small calendars already occurs in Bunch and Johnson~\cite{bunch}. Our preset lower bound allows every deterministic placement. We obtain no limit for $kP_k$. Exercise opportunities may also arrive at random times~\cite{arrivals}, at a rate the holder may control~\cite{effort}.

\paragraph{Limited or costly observations.}
The recursion behind Theorem~\ref{thm:policy} is known. Bayraktar and Kravitz~\cite{detection} detect a change from $n$ observations, each timed from the earlier ones. Their value is the $n$th iterate of a jump operator (Proposition~2.3). The first optimal delay is measurable (Lemma~2.1), and the values converge to the value under continuous observation, with no rate stated (Corollary~3.2). Dyrssen and Ekström~\cite[Theorem~3.1]{testing} and Bayraktar, Ekström and Guo~\cite[Proposition~2.5]{disorder} prove the corresponding iteration when each observation has a cost. Both use the first optimal delay, which is measurable by Proposition~2.3 of the latter.

The closest work we found is Wang's thesis~\cite{wang}. It treats an American put on geometric Brownian motion without expiry, observed and exercised only at times chosen in this way, each at a cost $c>0$. With at most $n$ observations the value is the $n$th iterate of the jump operator (Theorem~2.4.1). Theorem~2.3.13 there states exponential convergence in $n$ to the value with unlimited observations at the same cost. The argument uses $c>0$ to keep the delays away from zero. Here expiry is finite, dates are free but limited in number, and the loss is measured against American exercise. None of these four works gives a rate for that comparison in the number of dates. They reveal the process only at the chosen times. By Theorem~\ref{thm:policy} this restriction would not change $D_k$.

Theorem~1 of Grill, Valko and Munos~\cite{grill} bounds by a multiple of $\log^2(1/\epsilon)$ the expected number of samples that locate the maximum of a Brownian path within $\epsilon$ with probability at least $1-\epsilon$. The authors report no known lower bound. Such sampling may revisit earlier intervals~\cite{minimum}. Here dates advance in time and the budget holds on every path.

The error studied here also differs from the bias in a Brownian crossing probability~\cite{supremum} and from the distance to a finitely supported measure in quantization~\cite{quantization}. For a specified contract one can approximate the value by quadrature~\cite{quadrature} or Fourier methods~\cite{chan}. Training an exercise policy may itself concentrate samples near a boundary~\cite{learning}. Our budget counts only the opportunities to exercise the put, regardless of the computational expense of finding the policy.

\section{Optimal decisions and strict loss}
\begin{theorem}[Attainment]\label{thm:policy}
For every real rate and $k\ge1$ an adaptive optimum exists. The next date and exercise decision can be Borel functions of current date and price, depending also on index and budget.
\end{theorem}
\begin{proof}
We iterate a jump operator as in~\cite{detection,testing,disorder,wang}, now with a finite expiry and no cost. Let $R_h f(t,x)=\EE[e^{-rh}f(t+h,S_h^x)]$ with fresh start $x$. At a date with $m$ later slots including expiry, set
\[
 U_1=\max(g,R_{T-t}g),\quad
 U_m=\max\{g,\max_{0\le q\le1} R_{q(T-t)}U_{m-1}\}
\]
for $m\ge2$. Continuity follows inductively by Gaussian coupling, domination by $Ke^{|r|(T-t)}$ for values and compact maximization. The least maximizer is Borel since it is at most $a\in[0,1]$ precisely when the maxima on $[0,a]$ and $[0,1]$ agree. For $m=1$ take $q=1$.
On reaching date $i$ without previous exercise, stopping pays $g$ and continuing commits to a known delay. The strong Markov property and backward induction bound conditional value by $U_{k-i}$ for $i<k$, including ties, since continuation requires $\theta\ge\tau_{i+1}$. For $k\ge2$ maximize $R_uU_{k-1}(0,s)$ over $0\le u\le T$ for the deterministic first date. Taking the least maximizers thereafter and stopping on equality with $g$ realizes every bound. For $k=1$ exercise at $T$.
\end{proof}

At positive rates, waiting below the boundary costs interest on the strike. Stopping above it before expiry sacrifices continuation value.
\begin{theorem}[Boundary]\label{thm:boundary}
For $r>0$ there is a continuous nondecreasing boundary $b$ on $[0,T]$, with $0<b(t)<K$ for $t<T$ and $b(T)=K$. Before expiry and for $x>0$, $V(t,x)=g(x)$ exactly for $x\le b(t)$. Thus $J_+=(b(0),\infty)$.
\end{theorem}
We use the classical American put theorem~\cite{peskir}, including optimality of exercise at the first time the price is at or below $b$, capped at expiry~\cite[Theorem~4.45, Lemma~4.49]{pascucci}. The value is continuous, convex and nonincreasing in price with slopes in $[-1,0]$, nonincreasing in time~\cite[Proposition~4.47]{pascucci} and $C^{1,2}$ in continuation. The boundary is continuous and nondecreasing~\cite[p.~3]{carr}, and smooth away from maturity~\cite{chen}. Put $Y_t=\sigma^{-1}\log(S_t/b(t))$. By the early exercise premium representation~\cite[equation (4.86)]{pascucci}, the discounted value plus accumulated discounted premium is a bounded martingale (condition the terminal representation at each time). Optional sampling gives
\begin{align}
 A-\EE[e^{-r\theta}g(S_\theta)] &=
 rK\EE\int_0^\theta e^{-rt}\ind_{\{Y_t<0\}}\,dt \notag\\
 &\quad+\EE[e^{-r\theta}G(\theta,S_\theta)].\label{eq:cost}
\end{align}
Indeed under the pricing measure the premium at $(t,x)$ equals the conditional expectation of $rK$ times discounted occupation below $b$ from $t$ to expiry. Adding the past integral gives the conditional expectation of one fixed integrable terminal variable, including the terminal payoff. The choice of strict inequality is immaterial by the continuous density at every positive time and Fubini.
The same decomposition applies from a stopping time with discount restarted there.

For $x=b(t)e^{\sigma y}$, $y>0$, we have $G(t,x)\le\min(K,x-b(t))\le C\sqrt y$ by monotonicity. For $t\le T_2=3T/4$ and $b(t)<x<K$,
\[
 G(t,x)\ge c\min(y^2,1).
\]
Indeed up to the midpoint of $b(t)$ and $K$, the equation
$\sigma^2 x^2 V_{xx}/2=rV-V_t-rxV_x$
bounds its right side below by $r(K-b(T_2))/2$. Integrate twice using $1+V_x\ge0$ and $x-b(t)\ge b(0)\sigma y$. Beyond the midpoint use monotonicity of $V+x-K$. Positive constants $c,C$ may change between estimates.

\begin{theorem}[Zero loss]\label{thm:zero}
For $k\ge1$, $0\le D_k\le P_k$. For $k=1$ both equal the American minus European price and vanish exactly for $r\le0$. For $k\ge2$ either loss vanishes precisely for $r\le0$ or $A=g(s)$. Otherwise both are strictly positive.
\end{theorem}
\begin{proof}
Inclusion orders the losses. For $r\le0$, $(Ke^{-rt}-e^{-rt}S_t)^+$ is a bounded submartingale by conditional Jensen, so expiry suffices. For $r>0$ expiry alone incurs positive occupation cost by full support at every positive time before expiry. With two slots immediate exercise is possible. If $A>g(s)$ take an optimizer. By triviality of $\FF_0$ the decision to exercise at zero is constant almost surely. Exercise there loses $A-g(s)>0$. If the holder continues, the first strictly positive date is deterministic almost surely by iteration through any initial ties. Up to that date the expected occupation cost is strictly positive.
\end{proof}

\section{A rule with small loss}\label{sec:rule}
\begin{theorem}[Construction]\label{thm:rule}
Let $r>0$ and $0<\epsilon<1$. There are $0<\zeta\le1/8$ and $0<x_n<1$ depending only on the contract parameters and $\epsilon$. Starting at time zero with $s\in J_+$, set date $i$ for $1\le i<k$ from the preceding state $(t,y)$ in time and scaled distance, using $n=k-i$. When $t<T$ and $y>0$ add the largest gap satisfying
\[
 0\le h\le\min(T-t,x_n y^2),\qquad
 \sigma^{-1}\log\frac{b(t+h)}{b(t)}\le\zeta y.
\]
Otherwise set the date to $T$. Append $\tau_k=T$. Exercise on the first nonpositive distance among the first $k-1$ dates, defaulting to $\tau_{k-1}$. This is an adaptive Markov policy for every $k\ge2$. Uniformly on compact $J\subset J_+$ its loss is at most $K\exp(-(1-\epsilon)\sqrt{k/8})$ for all sufficiently large $k$.
\end{theorem}
\begin{proof}
Continuity and monotonicity give a closed interval of feasible gaps with positive maximum at every $t<T,y>0$. Its maximum is Borel since exceeding or equalling a fixed gap means that gap is feasible. The first choice uses the given deterministic $s$.

Fix $0<\eta<1/4$, $c_0=\max(1,|r/\sigma-\sigma/2|)$, $y_0=\eta/(16c_0)$ and $\beta=2c_0/y_0$. With $n$ dates left to set before the compulsory last slot bound remaining loss by $C_n e^{-\beta t}\sqrt y$. The initial bound for $n=0$ follows from the upper estimate on $G$. We show that for $x=x_n$ sufficiently small we may take
\begin{align}
 C_n&=(1-(1-\eta)x/8)C_{n-1}
       +\Gamma e^{-a/x},\label{eq:rec}\\
 a&=(1-2\zeta)^2/2,\qquad
 \Gamma=rKT^{3/4}e^{\beta T}.\notag
\end{align}
Write $D=\sigma^{-1}\log(b(t+h)/b(t))$. Since $c_0h\le c_0\sqrt{Tx}\,y\le\zeta y$, crossing during the step requires a Brownian fall of at least $(1-2\zeta)y$. Reflection bounds its probability by $e^{-a/x}$. Use $h\le T^{3/4}\sqrt y$ in the first term of \eqref{eq:cost}.

At expiry there is no remaining cost. Otherwise either $D=\zeta y$ or $h=xy^2$. In the first case Jensen bounds $\EE\sqrt{Y_{t+h}^+}/\sqrt y$ by
$(1-\zeta+c_0\sqrt{Tx}+\sqrt x)^{1/2}\le1-\zeta/4\le1-x/8$
for small $x$. In the second case drop $D$ and bound $Y_{t+h}/y$ above by $1+v$ with $v=d+\sqrt x\,N$, $d=c_0h/y$ and $N$ standard normal. For $v\ge-1$,
\[
 \sqrt{1+v}\le p(v)=1+v/2-v^2/8+v^3/16.
\]
Indeed $p$ increases from $5/16$ and $256(p^2-1-v)=v^4(20-4v+v^2)$. Normal moments give $\EE p(v)\le1-x/8+d$ for $x,d\le1$. On $v<-1$ the absolute polynomial contributes at most $Ce^{-1/(4x)}\le\eta x/16$ by Cauchy--Schwarz. If $y\le y_0$, then $d\le\eta x/16$. Otherwise $d\le c_0h/y_0$ and $1-(1-\eta/2)x/8\ge1/2$, so multiplication by $e^{-\beta h}$ absorbs $d$. This proves \eqref{eq:rec}.

Use a sufficiently small constant $x_*$ for the first $n_0$ steps of the recursion until $C_{n_0}$ is at most twice its fixed point $8\Gamma e^{-a/x_*}/((1-\eta)x_*)$. Thus $L_{n_0}=\log(1/C_{n_0})$ can be arbitrarily large with $(1+\eta)L_{n_0}>a/x_*$. Subsequently choose $x_n=a/((1+\eta)L_{n-1})$. Since $\Gamma e^{-\eta L_{n-1}}\le\eta x_n/8$ for large $L_{n-1}$,
\[
 L_n-L_{n-1}\ge(1-2\eta)x_n/8,\quad
 L_n^2-L_{n-1}^2\ge\frac{(1-2\eta)a}{4(1+\eta)}.
\]
This also keeps $x_n\le x_*$. The last lower bound approaches $1/8$ as $\eta,\zeta$ decrease to zero. Choose them so it exceeds $(1-\epsilon)^2/8$. The initial factor $\sqrt{Y_0}$ is bounded on $J$, giving the claim with $n=k-1$.
\end{proof}

\section{What every calendar must spend}
\begin{theorem}[Necessary budget]\label{thm:lower}
Fix $r>0$, $0<\delta<1$ and compact $J\subset J_+$. There is a threshold $L_0$ depending only on the contract, $J$ and $\delta$. For every $s\in J$, $k\ge1$ and $L\ge L_0$, if an adaptive calendar with $k$ slots and an admissible exercise time lose at most $Ke^{-L}$, then $k\ge(8-\delta)L^2$.
\end{theorem}
\begin{proof}
Take $J$ nonempty. We construct a probability law under which paths spend a long time close to the boundary without touching it. We charge long announced gaps at the instant they become known, before that law can bias the future crossing event.

\paragraph{A strip in logarithmic distance.}
Fix $0<\eta<1/4$, $0<\omega<1$, $m\ge1$. Write
\[
 \lambda=\tfrac18+\tfrac{\pi^2}{8m^2},\quad
 u_*=(1-\eta)L/\lambda,\quad
 a=\tfrac12 e^{-m}\sqrt{T/u_*}.
\]
On $[0,T_2]$, $dY=dB+\mu(t)dt$ with $\mu=r/\sigma-\sigma/2-b'/(\sigma b)$ continuously differentiable. Let $H$ be first contact with $a$ from above, infinite if absent through $T_2$. For large $L$, $Y_0>a$ uniformly. Write $H_0=H\wedge(T/4)$ and $E=\{H\le T/4\}\in\FF_{H_0}$. Its probability exceeds a constant $p>0$ uniformly by the Gaussian law at $T/4$ starting at $\max J$.
On $E$ use
\[
 Z_t=\log(Y_t/a),\qquad U(t)=\int_H^t Y_v^{-2}\,dv
\]
until the first time $\rho$ when $|Z|=m$ or $U=u_*$. Then $\rho-H\le a^2e^{2m}u_*=T/4$. On the complement put $\rho=H_0$. On the strip $Y\le ae^m\le1$ and $S<K$ for large $L$, since $b(T_2)<K$.

Remove the drift after $H$ on $E$ through $T_2$ by Girsanov's theorem, with density the stochastic exponential of $-\int\ind_E\ind_{\{t>H\}}\mu(t)\,dB_t$. The integrand is bounded and predictable. The resulting law $\widetilde{\PP}$ agrees with $\PP$ at $H_0$. Up to any stopping time $H_0\le N\le\rho$, the log inverse density on $E$ is
\[
 \mu(N)Y_N-\mu(H)a-
 \int_H^N(\mu'Y+\mu^2/2)\,dt
\]
by integration by parts, hence bounded below uniformly. Off $E$ the density is one.

Under $\widetilde{\PP}$, conditionally on $\FF_{H_0}$ on $E$, Itô's formula and Brownian time change make $Z$ a Brownian motion with drift $-1/2$ in clock $U$ until cutoff. The function $\psi(z)=e^{z/2}\cos(\pi z/(2m))$ vanishes at both ends and satisfies $(\psi''-\psi')/2=-\lambda\psi$. Thus $e^{\lambda U}\psi(Z)$ stopped at cutoff is a bounded martingale starting at one. Use its terminal value on $E$, and one otherwise, as density of $Q$ relative to $\widetilde{\PP}$. Then $Q$ agrees with $\PP$ at $H_0$ and on $E$ reaches $u_*$ without exit almost surely.

For a stopping time $\nu$ and nonnegative $\FF_\nu$-measurable $R$, write $I=E\cap\{H\le\nu\le\rho\}$. We have
\begin{equation}\label{eq:transfer}
 \EE[R\ind_I]\ge c\EE_Q[R e^{-\lambda U(\nu)}\ind_I].
\end{equation}
Indeed clip $\nu$ to $[H_0,\rho]$ to obtain $N$. The restricted variable is measurable at $N$ since $I=E\cap\{\nu=N\}$. Apply the inverse density bound there and $\psi\le e^{m/2}$. Clock expressions are evaluated only on $I$.

\paragraph{Exercise is unlikely before cutoff.}
Assume the loss bound in the theorem. On $\{\theta<H_0,S_\theta<K\}$, $G\ge ca^2$. On $\{\theta<H_0,S_\theta\ge K\}$, waiting for $H$ if it comes by $T/4$ and otherwise until expiry gives
$G=V\ge c\PP(E\mid\FF_\theta)$
since $b(T/4)e^{\sigma a}$ stays below $K$ by a fixed margin. These two events are observable at exercise. Integrating in \eqref{eq:cost} shows
$\PP(E,\theta<H)\le CL e^{-L}$. This event is known at $H_0$ so the bound transfers to $Q$. Within the strip $G\ge ca^2e^{-2m}$. Applying \eqref{eq:transfer} at exercise gives
$Q(E,H\le\theta\le\rho)\le CL e^{-\eta L}$.

\paragraph{Long gaps.}
At any stopping time $\nu<T$ the first listed date $d(\nu)$ strictly after $\nu$ is known. Indeed adjoin $\tau_0=0$ and partition by $\tau_i\le\nu<\tau_{i+1}$. On each piece the next date is already measurable at $\tau_i$, and the last tie is selected. Thus $d(\nu)$ is itself a stopping time. Start on $E$ at $H$ and iterate $d$ while strictly below $\rho$, using infinity elsewhere. These checkpoints are stopping times since $d<\rho$ is observable at $d$. There are at most $k$, as $T>\rho$.

Put $X(u)=(1+\eta)/(2(L-\lambda u))$ for $0\le u\le u_*$. Let $\nu$ be the first checkpoint with $\theta>\nu$ and $d(\nu)-\nu>h'=X(U(\nu))Y_\nu^2$, infinite if none. Both tests are observable. For a checkpoint inside a gap, the right endpoint has already been announced. In particular this remains true when the checkpoint is $H$, even though $H$ need not itself be an exercise date. On this event $\theta\ge\nu+h'$ and $\nu+h'\le T_2$ for large $L$. Under the original law, conditionally at $\nu$, for $(1-\eta/4)h'\le v\le h'$ the chance of $Y_{\nu+v}<0$ is at least $\Phi(-z)$, where $\Phi$ is the normal distribution function and
\[
 z=\frac{Y_\nu+Mv}{\sqrt v},\qquad M=\sup_{[0,T_2]}|\mu|.
\]
With $u=U(\nu)$, $X=X(u)$,
\[
 \frac{z^2}2\le\frac{(1+MXY_\nu)^2}{2(1-\eta/4)X}
 \le\frac{L-\lambda u}{1+\eta/2}+C.
\]
Here $(1+\eta)(1-\eta/4)\ge1+\eta/2$ and $Y_\nu\le1$. Integrating $\Phi(-z)\ge ce^{-z^2/2}/(1+z)$ gives a conditional occupation lower bound
\[
 cL^{-3/2}Y_\nu^2\exp(-(L-\lambda u)/(1+\eta/2)).
\]
Transfer this known bound at $\nu$ by \eqref{eq:transfer}. We never transfer the future path. Since $Y_\nu^2\ge ca^2$ and $L-\lambda u\ge\eta L$, \eqref{eq:cost} yields
\[
 Q(\nu<\infty)\le CL^{5/2}\exp(-\eta^2 L/(2+\eta)).
\]

\paragraph{Counting intervals.}
Set $d_0=e^2(1+\eta)/(2\eta L)$. Except on a set of $Q$-probability tending to zero on $E$, the oscillation of $Z$ over any clock interval of length at most $d_0$ is at most $\omega$. To see this, partition into windows of length $d_0$, truncating the last. Under $\widetilde{\PP}$ the drifted Brownian probability of survival to $u$ is bounded by $Ce^{-\lambda u}$. Indeed the drift change on survival costs at most $e^{m/2-u/8}$ and the driftless survival probability from zero is at most $(4/\pi)e^{-\pi^2u/(8m^2)}$ by the alternating sine series for the killed heat equation. For a window starting at $u$, the density at its end is bounded by $e^{m/2+\lambda(u+d_0)}$ and vanishes after exit. The Markov property at $u$ and reflection therefore bound the $Q$-probability of oscillation above $\omega/2$ in that window by $Ce^{-c\omega^2/d_0}$. Sum over $O(L^2)$ windows and use adjacency.

Consequently some path on $E$ reaches $u_*$ with this modulus, no early exercise and no long gap. From a checkpoint at clock $u_j$ the distance stays above $Y_j e^{-\omega}$ for the first $\min(d_0,u_*-u_j)$ clock units, writing $Y_j$ for distance there. Until the next date or cutoff the clock can thus advance at most $e^{2\omega}X(u_j)<d_0$ by continuity. The intervals cover the clock and $X$ increases. Hence
\[
 k\ge e^{-2\omega}\int_0^{u_*}\frac{du}{X(u)}
 =e^{-2\omega}(1-\eta)L^2/\lambda.
\]
Take $m$ large and $\omega,\eta$ small to obtain the required coefficient. Every threshold used above is uniform in the calendar, $s\in J$ and the Brownian realization space.
\end{proof}

\section{The rate and its inverse}
\begin{theorem}[Range of uniformity]\label{thm:rate}
For $r>0$ the limit in Theorem~\ref{thm:main} holds uniformly on compact subsets of $J_+$ and fails to be uniform on all of $J_+$. For fixed $k\ge2$, $D_k(s)$ tends to zero both as $s\downarrow b(0)$ and as $s\to\infty$.
\end{theorem}
\begin{proof}
Write $L_k=\log(K/D_k)$. The construction gives $\liminf_k\inf_J L_k/\sqrt k\ge1/\sqrt8$ on nonempty compact $J$. Thus $L_k$ eventually exceeds the threshold in Theorem~\ref{thm:lower}. By attainment, $L_k^2\le k/(8-\delta)$ there. Let $\delta$ decrease to zero. At the left endpoint use $D_k\le G(0,s)$, and at infinity use $D_k\le K\PP(\min_{t\le T}S_t<K)\to0$ by path continuity and scaling. Thus $L_k$ is unbounded on the whole region for each such $k$.
\end{proof}

\begin{theorem}[Date count]\label{thm:dates}
For $r>0$, $s\in J_+$ and $0<\epsilon<1$, the least $n\ge1$ with $D_n\le\epsilon K$ exists. Uniformly on compact subsets of $J_+$, $n/\log^2(1/\epsilon)\to8$ as $\epsilon\downarrow0$.
\end{theorem}
\begin{proof}
Padding makes loss nonincreasing. The rate gives existence, and continuity from the compact maximization in Theorem~\ref{thm:policy} gives a positive minimum for each fixed budget on a nonempty compact subset. Hence $n$ diverges uniformly. Apply the rate on both sides of $L_{n-1}<\log(1/\epsilon)\le L_n$.
\end{proof}

\section{Calendars fixed at inception}
\begin{theorem}[Preset comparison]\label{thm:preset}
For $r>0$ and $s\in J_+$ there is $c>0$ depending only on parameters and start such that $c/k\le P_k(s)\le rKT/k$ for every $k\ge1$. For $0<\epsilon<1$ the least budget for $P_k\le\epsilon K$ exists and lies between positive constant multiples of $1/\epsilon$.
\end{theorem}
\begin{proof}
Round first boundary contact $\tau$ up to the next multiple of $T/k$, using expiry if no earlier contact occurs. At contact the discounted conditional payoff after delay $v$ is at least $Ke^{-rv}-S_\tau$ by the martingale property. Thus the loss is at most $rKT/k$.

Let $q=\PP(\tau\le T/2)>0$. On this interval the contact law has a density by bounded drift removal and the Brownian first passage density. Choose $\gamma>0$ so that for $h=\gamma/k$ the event $N$ of contact by $T/2$ within $h$ of any preset date has probability at most $q/4$, by absolute continuity and total length at most $2\gamma$. Put $e=q/8$. For large $k$ take $h\le\min(1,T/4)$, $M\sqrt h\le q/8$ and $\Phi(-M\sqrt h)\ge1/3$ with $M$ as above.

On contact by $T/2$, early stopping before contact with $S_\theta<K$ and $Y_\theta<e\sqrt h$ leads either to $N$ or to no hit in the next $h$. Given just these observable early stopping conditions and $\theta\le T/2$, reflection bounds the latter probability by $2\Phi(e+M\sqrt h)-1\le q/4$. After removing this exception and $N$, probability at least $q/2$ remains. For stopping before contact below strike with $Y_\theta\ge e\sqrt h$ the gap $G$ is at least $ch$. Above or at strike before contact, on the observable event $\theta<\tau,\theta\le T/2$, waiting for contact gives $G\ge c\PP(\tau\le T/2\mid\FF_\theta)$ since $b(T/2)<K$. Integrating charges at least $ch$ times the corresponding event probability in either case. If $\theta\ge\tau$ outside $N$ on contact by $T/2$, a condition known at $\tau$, exercise must wait at least $h$. Expected negative occupation over that time is at least $h\Phi(-M\sqrt h)$. Thus \eqref{eq:cost} gives the required lower bound uniformly in placement. Monotonicity extends it with a smaller constant to all budgets. The least count is between $c/(\epsilon K)$ and $\lceil rT/\epsilon\rceil$.
\end{proof}
Together with Theorems~\ref{thm:zero} and~\ref{thm:rate} this proves Theorem~\ref{thm:main}. The preset upper bound improves on the trivial strike bound when $k>rT$.
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar} ($594$ public declarations axiom-checked in the sealed snapshot; $590$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 9/9 exact (automated check only). Witnesses (BlackScholesAmericanPutSharpCalendar/axioms.out): 9 of 9 binder-inhabitation checks and 1 standalone sanity check checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($24$ definitions, $9$ theorem signatures), $9$ of $9$ binder-inhabitation checks and $1$ standalone sanity check checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/exact-loss-rate-exercise-dates-chosen-one-time}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Calendar loss & Lean Kernel & \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar.\allowbreak{}adaptive\_\allowbreak{}calendar\_\allowbreak{}loss} \\
Theorem~\ref{thm:policy}: Attainment & Lean Kernel & \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar.\allowbreak{}markov\_\allowbreak{}policy\_\allowbreak{}optimal} \\
Theorem~\ref{thm:boundary}: Boundary & Lean Kernel & \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar.\allowbreak{}exercise\_\allowbreak{}boundary} \\
Theorem~\ref{thm:zero}: Zero loss & Lean Kernel & \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar.\allowbreak{}zero\_\allowbreak{}loss\_\allowbreak{}classification} \\
Theorem~\ref{thm:rule}: Construction & Lean Kernel & \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar.\allowbreak{}explicit\_\allowbreak{}rule\_\allowbreak{}attains\_\allowbreak{}rate} \\
Theorem~\ref{thm:lower}: Necessary budget & Lean Kernel & \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar.\allowbreak{}schedule\_\allowbreak{}lower\_\allowbreak{}bound} \\
Theorem~\ref{thm:rate}: Range of uniformity & Lean Kernel & \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar.\allowbreak{}adaptive\_\allowbreak{}rate} \\
Theorem~\ref{thm:dates}: Date count & Lean Kernel & \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar.\allowbreak{}dates\_\allowbreak{}needed} \\
Theorem~\ref{thm:preset}: Preset comparison & Lean Kernel & \texttt{Black\allowbreak{}Scholes\allowbreak{}American\allowbreak{}Put\allowbreak{}Sharp\allowbreak{}Calendar.\allowbreak{}preset\_\allowbreak{}order} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Verification, data availability and use of AI}
Lean proves all nine statements by Gaussian comparison. Over the rationals the calculation checks the square of the cubic $p$ through degree $\val{degree}$ and the identity $2(1-\eta)-(1-\eta)^2=1-\eta^2$ left by the clock integral after integration by hand.

The companion materials include the Lean sources and the calculation. Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{degree}{6}{%
  \textbf{[MISSING VAL: #1]}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{degree}{six}{%
  \textbf{[MISSING WORD: #1]}}%
}